\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,margin=1.05in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath,graphicx,booktabs,microtype,xcolor}
\usepackage[round,authoryear]{natbib}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{12384E}
\definecolor{teal}{HTML}{03695C}
\hypersetup{pdftitle={Gaussian projection pursuit with several fitted scores},
pdfauthor={Joshua Nunley},colorlinks=true,citecolor=teal,linkcolor=ink,urlcolor=teal}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathcal N}

\newcommand{\Law}{\mathcal L}
\newcommand{\1}{\mathbf 1}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\dd}{\mathrm{d}}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\fin}{\hfill\rule{1.2ex}{1.2ex}\par}
\allowdisplaybreaks[1]
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\st}{\mathsf{St}}
\newcommand{\mat}{\mathbf X}

\begin{document}
\title{Gaussian projection pursuit with several fitted scores}
\author{Joshua Nunley}
\date{December 2026}
\maketitle
\thispagestyle{plain}
\begin{abstract}
Consider fitting a fixed number of orthogonal directions to an entire Gaussian
sample when the number of observations is proportional to dimension. Each
observation may carry a label depending on several unknown linear projections.
We study the set of possible joint empirical laws of labels and fitted scores.
This set need not be convex. For each fixed overlap with the unknown directions
a family of matrix inequalities describes the remaining freedom. The resulting
variational problem gives the limiting global training optimum uniformly in
the overlap. For bounded continuous scores no moment of the real label is
needed. The main technical step is a formula for a marked vector perceptron
on the space of orthonormal frames.
\end{abstract}

\section{Which joint laws can a fit produce?}

Let $X$ have independent standard Gaussian entries in $n$ rows and $d$
columns. Write $x_i$ for row $i$ as a column vector. Suppose $n/d\to
\alpha=1/u^2\in(0,\infty)$. We take one size per dimension and allow
arbitrary coupling across sizes. Let $\st(d,r)=\{W:W^\top W=I_r\}$ for
real $d$ by $r$ matrices. A frame $W$ may use the entire labeled sample.
Which distributions of $(y_i,W^\top x_i)$ can it produce?

Suppose for example that the label is one standard Gaussian coordinate.
A single fitted direction can return the label itself or its negative.
Can we instead reproduce their equally weighted mixture? With enough
observations per dimension even this is impossible. One direction must
serve all the rows, with just one overlap with the hidden direction.
Section~\ref{sec:multierm} gives the obstruction. Maximizing every linear
test of the empirical law would still miss it.

Theorem~\ref{th:multierm} gives the feasible laws and the optimal empirical
scores for a fixed number of hidden and fitted directions. The test uses
a new coupling for each admissible price. The scalar value for bounded
continuous tests is already covered by \citet[Theorem~1.6]{fusohnscalar}.
The question in higher dimension, including the choice of a common
matrix path, is posed by \citet[Conjecture~2.1]{mze}. We give the precise
conventions for that comparison after the theorem. Corollary~\ref{cor:unbounded-labels}
separates the assumptions needed for bounded scores from the stronger
moment conclusions.

Our starting point is a log integral on orthonormal frames. We use
the large inverse-temperature limit to calculate the best score and
the finite-temperature derivatives to produce laws at a given overlap.
A deletion argument then controls the second moment. The labels stay
fixed in this last argument. Throughout, $A:B=\tr(A^\top B)$,
$M(D)=\E DD^\top$, and $W_2$ is quadratic Wasserstein distance.
Frames in the log integral below have been rescaled by $\sqrt d$.

\section{Several projections without a computational restriction}\label{sec:matrixpressure}

A separate scalar optimization for each column would allow the same favorable direction to be used repeatedly. The unrestricted answer involves a \emph{path of matrices}. We first give the variational formula for a log integral over the frame. A linear statistic is obtained by cooling this integral. To recover an entire distribution, the important feature will be smoothness at positive temperature in the directions of the measured statistics.

In this section put $N=d$, $M=n$, $M/N\to\alpha=1/u^2\in(0,\infty)$. Take independent standard Gaussian $g_i\in\R^N$ and iid random marks $\theta_i$ independent of them. Write $\sigma_N$ for uniform probability on the scaled frames $U\in\R^{N\times r}$ with $U^\top U=NI_r$. For jointly measurable real potentials $h_\theta$ on $\R^r$ with a common bound and Lipschitz constant, define
\[
 Z_{N,M}=\int\exp\left(\sum_{i=1}^M h_{\theta_i}(U^\top g_i/\sqrt N)\right)
                  \dd\sigma_N(U).
\]
Use right-continuous nondecreasing positive semidefinite paths on $[0,1)$, ordered by matrix order, and write $q_*=q(1-)$ and $\bar q=\int_0^1q$. Let $\mathcal Q$ denote those with $q\preceq I$. We also use bounded paths $a$ without the upper constraint. Pair paths by $\langle a,q\rangle=\int_0^1\tr(a_s q_s)\,\dd s$.

For a step path $q$ with values $q_j$ on $[s_j,s_{j+1})$, $0=s_0<s_1<\cdots<s_l<s_{l+1}=1$, use independent Gaussian increments of covariances
\[
            q_0,\ q_1-q_0,\ \ldots,\ q_l-q_{l-1},\ I-q_l .
\]
Evaluate $h_\theta$ at their sum and integrate the increments out in \emph{reverse} order. For the integration with index $j$ use
\[
                f\mapsto s_j^{-1}\log\E\exp(s_j f),
\]
with expectation for $s_0=0$ and ordinary log moment for the last independent increment at $s_{l+1}=1$. Average over the mark only afterwards. Denote the answer by $\Phi(q)$.

Here is the cost from the frame. For step $q$ with $q_*\prec I$, put
\[
 C_s=I-sq_s-\int_s^1 q_v\,\dd v,\qquad
 2A(q)=\tr(C_0^{-1}q_0)+\log\det C_0+
               \int_0^1\frac{\log\det C_0-\log\det C_s}{s^2}\,\dd s .
\]
Set $A(q)=+\infty$ for a step path touching $I$ in any direction. We specify the lower semicontinuous extension in Section~\ref{sec:spinsupport}. Step paths alone suffice in the following formula.

\begin{theorem}[Marked vector perceptron on a spherical frame]\label{th:matrixpressure}
For fixed $r$ we have almost surely and in mean
\begin{equation}\label{eq:matrixpressure}
  \lim\frac1N\log Z_{N,M}
        =\inf_{q\in\mathcal Q\ {\rm step}}\big\{A(q)+\alpha\Phi(q)\big\}.
\end{equation}
Restricting to steps of equal length $1/J$ increases the answer by at most $\alpha r L^2/(2J)$ for common Lipschitz constant $L$. All matrix entries of an overlap may vary along the path. The matrices need not commute.
\end{theorem}

\lead{Approach and precedents.}
For one projection this is the spherical perceptron formula of \citet{spherepressure,fusohnscalar}, with random marks as in the latter reference. We follow the strategy of \citet[Sections~2--6]{fusohnscalar}, using a deleted observation to read off the derivative correlations, an integration by parts on the spins, insertion of a spin coordinate, and interpolation. The linear Gaussian field on a frame and concavity of its pressure follow from \citet[Propositions~2.13, 2.15--2.16 and Lemmas~2.14, 2.18]{stiefelchen}. We include a direct derivation of the support inequalities and the one-sided field estimate needed here. The observation potentials give a sum of generally non-Gaussian terms. Replacing their sum by a Gaussian process with matching covariance would not give the interpolation below.

The matrix step that identifies the spin response is particularly useful. Its two factors need not even look symmetric before the equation is solved. The product rule at a jump uses the left value of one factor and the right value of the other. It forces an inverse matrix identity and resolves the order of multiplication. This also identifies the precision of the inserted coordinate.

\subsection{Supporting prices on a frame}\label{sec:spinsupport}

For $a$ a bounded increasing positive semidefinite path set
\begin{align}
 B_s&=\ell+s a_s-\int_0^s a_v\,\dd v
       =\ell+\int_{(0,s]}v\,\dd a_v,\label{eq:Bpath}\\
 2S(a)&=\min_{\ell\succ0}
 \left\{\tr\ell-r-\log\det\ell-\tr\bar a+\tr(\ell^{-1}a_0)
           +\int_0^1\frac{\log\det B_s-\log\det\ell}{s^2}\,\dd s\right\}.
                                                    \label{eq:stiefelsource}
\end{align}
In the notation of \citet[(1.9)]{stiefelchen}, $S(a)=-\psi_0(a/2)$. The minimum is attained uniquely. Indeed the integral and the inverse term are nonnegative and convex in $\ell$. For the former use
$\log\det(\ell+E)-\log\det\ell=\int_0^1\tr((\ell+tE)^{-1}E)\,\dd t$ for $E\succeq0$. Integrability locally uniformly in $\ell$ follows from
\[
 \int_0^1 (B_s-\ell)\frac{\dd s}{s^2}=\bar a-a_0 .
\]
The remaining $\ell$ terms are coercive and strictly convex. Use $B$ at this minimum and $\beta=B_*$ unless otherwise specified.

\begin{lemma}[Matrix support]\label{lem:matrices}
There is an increasing path $\widehat q(a)\in\mathcal Q$, constant on every plateau of $a$, specified by
\begin{equation}\label{eq:BC}
 q_0=\ell^{-1}a_0\ell^{-1},\qquad
 B_s C_s=I\quad(0\le s<1).
\end{equation}
It obeys $q_*\prec I$ and
\begin{equation}\label{eq:spherebeta}
 \beta=I+a_*-\int_0^1 a_s q_s\,\dd s=(I-q_*)^{-1}.
\end{equation}
On step paths $a$ the minimum over step paths $q$ of $A(q)-\langle a,q\rangle/2$ is $S(a)$, attained at $\widehat q(a)$. Defining on all $\mathcal Q$
\begin{equation}\label{eq:dualA}
     A(q)=\sup_{a\ {\rm step}}\{S(a)+\langle a,q\rangle/2\}
\end{equation}
preserves the stated costs on step paths. For any bounded $a$,
\[
           A(\widehat q(a))=S(a)+\langle a,\widehat q(a)\rangle/2 .
\]
Call any pair $(q,a)$ attaining this equality with $q$ in place of $\widehat q(a)$ a supporting pair. For two such pairs,
$\langle q-q',a-a'\rangle\ge0$.
\end{lemma}
\textit{Proof.}
First take step paths. We give the convexity check since matrix order is essential. Write
\[
 T_s h=sh_s+\int_s^1h_v\,\dd v,\qquad
        \int_0^1(T_s h-\bar h)\frac{\dd s}{s^2}=\bar h-h_0 .
\]
The identity follows by summing jumps. At $q_*\prec I$ write $D_s=C_s^{-1}$. Differentiate on a common grid in a symmetric direction $h$ to obtain
\begin{align*}
 2A'(q)[h]
 &= \tr(D_0 q_0 D_0\bar h)
     +\int_0^1\tr((D_s-D_0)T_s h)\frac{\dd s}{s^2}\\
 &= \langle b,h\rangle,\qquad
      b_0=D_0 q_0 D_0,\qquad \Delta b_s=\Delta D_s/s\quad(s>0).
\end{align*}
Here $\Delta$ denotes a jump, and the second line uses
$\int_t^1 T_s h\,\dd s/s^2=t^{-1}\int_t^1h_s\,\dd s$. The path $b$ is increasing. For $\|H\|_D^2=\tr(DHDH)$ and $H_s=T_s h$, the second derivative is
\begin{align*}
 2A''(q)[h,h]
   ={}& \|\bar h\|_{D_0}^2+2\tr(D_0q_0 D_0\bar h D_0\bar h)\\
    &+\int_0^1\left(\|H_s\|_{D_s}^2-\|H_s\|_{D_0}^2+
                    \|H_s-\bar h\|_{D_0}^2\right)\frac{\dd s}{s^2}.
\end{align*}
To see the last term use the identity for $\bar h-h_0$ on the derivative of $q_0$. Every displayed contribution is nonnegative. In particular $D_s\otimes D_s\succeq D_0\otimes D_0$. This proves convexity without commuting $D_s$ and $H_s$.
For step $a$, minimize~\eqref{eq:stiefelsource} and form $q_0$ as in~\eqref{eq:BC} with jumps $\Delta q_s=(B_{s-}^{-1}-B_s^{-1})/s\succeq0$. Differentiation in $\ell$ gives
\[
      I-\ell^{-1}-q_0+
           \int_0^1(B_s^{-1}-\ell^{-1})\frac{\dd s}{s^2}=0.
\]
Thus $I-\ell^{-1}=\bar q$. The jumps and the initial value give $C_s=B_s^{-1}$, so $q_*\prec I$ and $b=a$ in the derivative calculation. Moreover
\begin{equation}\label{eq:matrixordered}
 B_s q_s=a_s\left(I-\int_s^1 q_v\,\dd v\right)-\int_0^s a_v q_v\,\dd v .
\end{equation}
Indeed it holds at zero and at jumps $B_{s-}\Delta q_s=\Delta a_s C_s$. Both sides are constant between jumps. At $1-$ this gives~\eqref{eq:spherebeta}. Taking traces gives $\tr\ell-r=\tr\bar a-\langle a,q\rangle$. Substitution into~\eqref{eq:stiefelsource} yields $S(a)=A(q)-\langle a,q\rangle/2$, a minimum by convexity on every refined grid. Conversely for any step $q$ with $q_*\prec I$ the above $b$ has $\ell=D_0$ as its stationary point by the same calculation. Hence~\eqref{eq:dualA} holds there. At a singular endpoint take the supports for $(1-\epsilon)q$ and use positivity of their slopes. The costs diverge as $\epsilon\downarrow0$. If $C_0$ becomes singular, $\tr(C_0^{-1}-I)+\log\det C_0$ diverges provided $q_0=I-C_0$ on its degenerating subspace. This is the case in each limiting null direction, since $q_s\preceq I$ and $\bar q$ equals $I$ there. Otherwise the integral diverges by the last plateau. The same argument restricted to the orthogonal complement of those null directions gives a lower bound there.

For bounded general $a$, the same construction uses
\[
              \dd q_s=-s^{-1}\dd(B_s^{-1})
                        =B_{s-}^{-1}\,\dd a_s\, B_s^{-1},
                           \qquad 0<s<1 .
\]
This is a finite positive matrix measure, by monotonicity of $B$ and boundedness of its inverse. At continuous points the two inverses agree, while at jumps the formula is the inverse difference identity. The stationarity calculation,~\eqref{eq:BC} and~\eqref{eq:matrixordered} hold by the product rule, with the same multiplication order as at a jump. Conversely if~\eqref{eq:BC} holds with some $\ell\succ0$ in~\eqref{eq:Bpath}, then $I-\ell^{-1}=\bar q$ and $\dd B_s^{-1}=-s\,\dd q_s$ give stationarity, so this solution is unique.

For clarity about continuity, the step formula as an infimum makes $S$ Lipschitz in $L^1$ on step paths since $0\preceq q\preceq I$. For left grid approximations to a fixed bounded $a$, the expression in~\eqref{eq:stiefelsource} converges locally uniformly in $\ell$ to the displayed formula. On $0<s<\delta$ the integral there is bounded by $\|\ell^{-1}\|_{\op}\tr(a_\delta-a_0)$ uniformly, using~\eqref{eq:Bpath}. Away from zero use dominated convergence. Minimizers lie in a common compact set by coercivity, so they converge and $S$ is the continuous extension. The corresponding responses converge in $L^1$ by subsequence compactness of bounded increasing matrix paths. In fact $I-T_s q=B_s^{-1}$ passes to the limit at continuity points, and the variation near zero is bounded by a constant times $\tr(a_\delta-a_0)$. Thus the initial identity holds too, which gives uniqueness. Compactness here follows by scalar Helly selection on quadratic forms. Pass to the limit in the supporting inequalities against any fixed step path of prices and use continuity of $S$ to get the asserted equality in~\eqref{eq:dualA}. Adding the inequalities for two supports proves the final claim.\fin
\lead{A linear field and its Gaussian integral.}
Use a finite Ruelle probability cascade on the grid $s_j$ as in \citet[Chapter~2]{panbook}. Its leaf weights are denoted by $w_\eta$. Pair ancestry has level $j$ with probability $s_{j+1}-s_j$, where level $l$ means the same leaf. A marked Gaussian field of path $a$ on the tree has common root covariance $a_0$ and independent increments on edges with covariances $\Delta a_{s_j}$. Thus the total covariance at one leaf is $a_*$. Let $W(\eta)$ have $N$ independent rows of this field. Then
\begin{equation}\label{eq:linearspin}
 \limsup_{N\to\infty}\frac1N\E\log\sum_\eta w_\eta
        \int e^{W(\eta):U-N\tr a_*/2}\dd\sigma_N(U)
          \le S(a).
\end{equation}
The colon is the Frobenius inner product. Equality follows from the cited result of \citet{stiefelchen}. We verify the direction needed for the proof.

First consider a single row with the reference standard Gaussian $\gamma_r$ and any symmetric terminal precision $b$ such that $b-a_*+\bar a\succ0$. Set $\ell=b-a_*+\bar a$ and form $B$ by~\eqref{eq:Bpath}, so $B_*=b$. The Gaussian recursion gives
\begin{align}
 L(a,b)&=\E\log\sum_\eta w_\eta
      \int e^{W_1(\eta)^\top z-z^\top(b-I)z/2}\dd\gamma_r(z)\nonumber\\
 &=\tfrac12\left[-\log\det b+\tr(\ell^{-1}a_0)
       +\sum_{j=1}^l\frac{1}{s_j}
          \log\frac{\det B_{s_j}}{\det B_{s_j-}}\right].
                                                        \label{eq:spinintegral}
\end{align}
Indeed after the final Gaussian integral, the quadratic coefficient on the field is $b^{-1}$. Integrating the next increment of covariance $\Delta a$ with logarithmic mass $s$ changes the inverse coefficient from $B_s$ to $B_s-s\Delta a$ and contributes the indicated log determinant. The root is averaged without tilt. This uses the cascade change of weights, equivalently the successive log moment recursion. The formula is additive for independent rows on the same tree. Summation by parts gives
\[
             S(a)=\min_{b-a_*+\bar a\succ0}
                  \{L(a,b)+\tfrac12\tr(b-I-a_*)\}.
\]
In particular $S(a)+\langle a,\widehat q(a)\rangle/2=L(a,\beta)$.

To compare to a uniform frame, restrict an $N\times r$ standard Gaussian array in the last calculation to where its normalized Gram has square root $P$ within $\delta$ of $I$. This event has probability tending to one. The array is $UP$ with independent uniform frame and Gram. The quadratic term in the exponent then differs from $-N\tr(b-I)/2$ by $O_b(N\delta)$. For each such $P$ replacing the linear term $W:UP$ by $W:U$ changes the expected log integral by $O_a(N\delta)$, by Gaussian interpolation since both diagonal and cross covariances change uniformly by that amount. Jensen in $P$ gives a lower bound on the unrestricted Gaussian integral's expected logarithm. Sending $\delta\downarrow0$ and minimizing proves~\eqref{eq:linearspin}.

We will also use $L(a,b)$ for a bounded general path. Take the limit of the right side of~\eqref{eq:spinintegral} for left grid approximations, extending the last grid value to $a_*$ on the last interval. The same integration by parts and estimate near zero as above show convergence for this fixed $a$, locally uniformly in $b$ when $b-a_*+\bar a$ stays positive definite. Consequently $L(a,\beta)=A(\widehat q(a))$ also for general bounded $a$.

\subsection{Random overlap arrays}\label{sec:frametree}

Here are the details needed to use replicas, meaning conditional independent draws from a random probability measure. We keep $h_\theta$ bounded with uniformly bounded derivatives through order three for the proof. Smooth convolution at the end suffices. All random marks and Gaussian inputs mentioned separately are independent. The replication notation $\E\langle\cdot\rangle$ averages both the random environment and the draws, always at fixed perturbation coefficients.

Fix trial paths $q^0,a^0$ on a common finite grid. Append a level to a constant grid if necessary. Label the common ancestry level $j$ of two leaves by $\rho=j/l$, including one for equal leaves. Write $\rho^0(s)=j/l$ on $[s_j,s_{j+1})$ and use step paths as functions of these labels. Let $Y_i(\eta)$ be independent Gaussian fields with path $q^0$ and $W(\eta)$ have independent rows with path $a^0$. In addition use $M$ standard Gaussian $r$-vectors $z_i$ integrated against their product measure. For $0\le t\le1$ define
\begin{align}
 X_i&=\sqrt{t/N}\,U^\top g_i+\sqrt{1-t}
           \left(Y_i(\eta)+(I-q^0_*)^{1/2}z_i\right),\nonumber\\
 H_t&=\sum_{i\le M}h_{\theta_i}(X_i)+\sqrt{1-t}\,W(\eta):U
          -\tfrac N2(1-t)\tr a^0_*+V_N(U,\eta).
                                                  \label{eq:matrixinterp}
\end{align}
Use weights proportional to $e^{H_t}$ against $\sigma_N$, the cascade weights and the product Gaussian on $z$. Let
$R_{ij}=U_i^\top U_j/N$ for two replica frames, where subscripts on frames label replicas, and $\rho_{ij}$ their leaf overlap. Their joint law can vary with $N,t$ and the perturbation. Nevertheless $\rho_{12}$ always has the law of $\rho^0(V)$ for uniform $V$ on $[0,1]$. This follows from the marked cascade identity stated next.

\lead{Cascade facts.}
We use the following standard properties of the Ruelle probability cascade \citep{panbook,ultrapan}. We give details of the change of measure to indicate the independence used later. Given the common root, use independent marks at siblings conditional on all ancestral marks, with the same conditional law and independently of the Poisson points. At a leaf multiply its weight by a positive function of the marks on the branch and normalize. Assume the positive recursive fractional moments below are finite and the root log value is integrable. This permits the Gaussian integral in~\eqref{eq:spinintegral}, where the precisions at the successive levels are positive. The log of the multiplying function evolves up the tree under the same log moments as for $\Phi$ at all positive masses below one. Its root average gives the expected log normalizer. After relabeling children, the reweighted tree of masses has the original law independently of the new marks. If $F_j$ is the log value after descendants of level $j$ have been integrated, the conditional mark law at that level is tilted by
\[
                       \exp\{s_j(F_j-F_{j-1})\}\quad(1\le j\le l)
\]
using the value before drawing the child as $F_{j-1}$. The root keeps its original law. Indeed the child weights are Poisson points with intensity proportional to $x^{-1-s_j}\dd x$. Multiplication by $\exp(F_j-F_{j-1})$ preserves this intensity after averaging the marks, and tilts the marks as stated. The products telescope over a branch. Independent final variables integrated at a leaf are first tilted at mass one, separately in each replica. This argument applies conditional on any common disorder, even if the leaf multiplier is an integral over a whole spin system. The conditional logarithm of the normalizer has bounded fluctuations about the root value in $L^2$, with a bound depending only on the grid. Indeed apart from the root value it is a difference of logarithms of two total unnormalized cascade masses of the same law. Their log second moments are finite, since the first branching sum has a positive stable law up to scale by Poisson scaling and the later levels have the requisite smaller moments.

We write $(v_{ij})_{i\ne j}$ for a continuous cascade array, with uniform marginal on $[0,1]$. Only its finite-dimensional distributions are needed. Rounding each $v_{ij}$ to grid cells gives exactly common ancestry levels on that grid. Equivalently it is the ultrametric array with that marginal and the Ghirlanda--Guerra identities. In particular for $v_{12}=s$, the conditional distribution of $(v_{13},v_{23})$ has the four parts
\begin{equation}\label{eq:tree3}
 \tfrac12\int_0^s\delta_{(v,v)}\dd v+
 \tfrac{s}{2}\delta_{(s,s)}
   +\tfrac12\int_s^1\left(\delta_{(s,v)}+\delta_{(v,s)}\right)\dd v .
\end{equation}

\begin{lemma}[Synchronized arrays]\label{lem:treeframes}
One can choose centered Gaussian perturbations $V_N$ with covariance $N^{2b}K(R_{12},\rho_{12})$ for fixed $1/4<b<1/2$ and bounded uniformly Lipschitz $K$ depending on auxiliary amplitudes. They change normalized expected log integrals by $o(1)$ and are independent of the channels and of $t$. From any sequence one can extract a subsequence on which, for almost every choice of amplitudes and time, every further joint array limit has off-diagonal law
\begin{equation}\label{eq:syncframe}
               (q(v_{ij}),\rho^0(v_{ij}))_{i\ne j}
\end{equation}
for some deterministic $q\in\mathcal Q$. The same selection can cover $t=1$ and any fixed finite list of row counts differing by bounded amounts. The paths need not initially be the same.
\end{lemma}
\textit{Proof.}
Use the bounded positive definite kernels
\[
       \rho,\qquad
       \operatorname{Re}\big((z^*R_{12}z)^p\big)
\]
where in the second expression the real part is taken \emph{after} raising the scalar to the power $p\ge1$, and $z$ runs over a countable dense set of complex unit vectors. These are Gram kernels of ancestral indicators and of tensor powers viewed as real vectors. Include all positive integer powers of rational convex combinations of these kernels. Write $K_j$ for the resulting countable family, with diagonal one. For independent Gaussian fields $G_j$ of these covariances take
\[
          V_N=N^b\sum_j c_j x_j G_j,\qquad
         K=\sum_j c_j^2 x_j^2 K_j,
\]
with independent uniform amplitudes $x_j\in[1,2]$ and positive $c_j$ decreasing sufficiently rapidly. The fields can be realized by independent Gaussian tensor coefficients on the marked tree. Indeed at each ancestry level the increment of any power of $\rho$ has nonnegative variance weight, and the ordinary products of spin Gram kernels are tensor products. Choose $c_j$ with $\sum c_j(1+\deg K_j)^2<\infty$ for uniform covariance and derivative bounds on contractions. Calculations with the fields can first use finite truncations, passing in Gaussian interpolation and integration by parts by uniform covariance and first derivative convergence. At fixed $N$ the exponential integrals and bounded replica averages also pass by Gaussian moments and positivity of the normalizers. The perturbation costs $O(N^{2b})$ in expected log integral by interpolation.

Here is the concentration step in detail. Write $F$ for the random log integral. Uniformly in amplitudes, including an extension of one of them to $[1/2,5/2]$, $\E|F-\E F|\le C\sqrt N$. First condition on all global marks and common Gaussian randomness and apply the log fluctuation bound for the cascade. The conditional mean, given by the root recursion, changes by at most $2\sup|h|$ upon resampling a row mark. It is $O(\sqrt N)$-Lipschitz in the global Gaussians by differentiating the integrand. For observation inputs the sum of squared gradient norms is at most $ML^2$ for each of the two sets of Gaussian inputs since $U^\top U=NI$. For a spin field this bound is $N\tr a^0_*$ and for the perturbation it is $O(N^{2b})$. Log integration preserves these bounds by averaging. Bounded differences and Gaussian Poincar\'e give the claim.

For fixed $j$ let $s=N^b c_j$. In the $x_j$ coordinate $F'=s\langle G_j\rangle$, $F''=s^2\langle(G_j-\langle G_j\rangle)^2\rangle$, and $|(\E F)'|=O(s^2)$ by Gaussian integration by parts. Integrating the second derivative gives a bounded mean thermal variance of $G_j$ on $[1,2]$. The two convex secant bounds with spacing $h$ give
\[
    \int_1^2\E|F'-(\E F)'|\,\dd x_j
                         \le C(\sqrt N/h+h s^2).
\]
Take $h\downarrow0$ slowly since $s^2/\sqrt N\to\infty$. Thus the mean replica fluctuation of $G_j/s$ about its disorder-averaged mean tends to zero in amplitude average. For any bounded test $f$ of the first $k\ge2$ overlaps (all pairs among $k$ replicas), Gaussian integration by parts in this same field now gives, writing $K_{iv}'=K_j(R_{iv},\rho_{iv})$ with the kernel index held fixed,
\[
 k\E\langle f K_{1,k+1}'\rangle
 =\E\langle f\rangle\E\langle K_{12}'\rangle
                 +\sum_{i=2}^k\E\langle f K_{1i}'\rangle+o(1).
\]
The kernel index in this display is independent of the replica indices. The error tends to zero in integrated absolute value, uniformly over tests of modulus at most one. Select a common subsequence for almost everywhere convergence of these error bounds over the stated parameters, systems and countably many kernels. Polynomial approximation gives the same identities in any limit for continuous functions of each listed scalar overlap, extending to measurable functions at the limit.
Apply the positivity and ultrametricity consequences of the scalar identities \citep{ultrapan,panbook}. The ordering argument is related to synchronization in \citet[Theorem~3]{pansync}. In particular $\operatorname{Re}((z^*R_{12}z)^p)\ge0$ simultaneously for every $p$ and $z$. A complex scalar with this property is real nonnegative, so $R_{12}$ is symmetric positive semidefinite, and at most $I$ by the frame constraint. Now the rational combinations and their powers give the identities for the whole block by polarization. For completeness, take two scalar overlaps from $\rho$ and the real quadratic forms. Each and their average are ultrametric. Two crossed values in the joint support would occur, up to small errors, on pairs $12,13$ with positive probability by the identities. The overlap on $23$ would have to equal the smaller value in each component, violating ultrametricity of the average. Hence the support is totally ordered in matrix and ancestry order, as in the synchronization argument of \citet{pansync}. The trace plus ancestry determines the pair on this support. Its law and the scalar identities determine the full array by ultrametricity, giving the cascade representation by quantiles \citep[Chapter~2]{panbook}. The ancestry marginal fixes its quantile to $\rho^0$. This proves~\eqref{eq:syncframe}.\fin

\subsection{How one observation changes the array}\label{sec:framemark}

In the recursion for $\Phi(c)$ on a step path $c\in\mathcal Q$, draw Gaussian increments by the tilted transitions described above, including the tilt of the last independent increment. Write $x$ for their sum, $h=h_\theta$, and $m_j$ for the conditional mean of $\nabla h(x)$ given the mark and all increments through level $j$. Define
\[
 p_c(s)=\E m_j m_j^\top \quad(s_j\le s<s_{j+1}),\qquad
 p_{\rm d}(c)=\E\nabla h(x)\nabla h(x)^\top .
\]
The path $p_c$ is increasing by conditional expectation and constant on plateaus of $c$, since no new information arrives at a zero increment. Its values lie between zero and $p_{\rm d}(c)$, of trace at most $L^2$. Two independent samples from the tilted cascade share increments through their common level and thereafter have conditionally independent increments, including the final increments even on the same leaf. Thus $p_c$ is exactly their conditional cross moment given the level, averaged over the mark.

\begin{lemma}[Observation response]\label{lem:obsframe}
The functions $\Phi,p_c,p_{\rm d}(c)$ extend continuously under $L^1$ convergence of paths, with $L^1$ convergence for the path response. The same order and plateau statements hold up to null sets. For step endpoints on a common grid
\begin{equation}\label{eq:channder}
 \frac{\dd}{\dd v}\Phi((1-v)c+v c')\Big|_{v=0+}
                  =-\tfrac12\langle p_c,c'-c\rangle .
\end{equation}
In particular $|\Phi(c)-\Phi(c')|\le(L^2/2)\int\|c_s-c'_s\|_{\op}\dd s$.

For the system~\eqref{eq:matrixinterp} take array-convergent refinements from Lemma~\ref{lem:treeframes} for the system and its one- and two-row deletions. Then the three spin paths agree, say with common path $q$. Put $c=(1-t)q^0+tq$. The change in expected log integral from restoring one row tends to $\Phi(c)$. With $X_i^j$ denoting the input at observation $i$ in replica $j$, define
\[
       P_{jk}=\frac1M\sum_{i\le M}\nabla h_{\theta_i}(X_i^j)
                                         \nabla h_{\theta_i}(X_i^k)^\top .
\]
In every joint limit with the arrays,
\begin{equation}\label{eq:gradmoment}
          P_{12}=p_c(v_{12}),\qquad P_{11}=p_{\rm d}(c)
                 \quad\text{almost surely}.
\end{equation}
The average of a one-replica continuous function of the observation and mark converges in mean square to its expectation under the marked recursion, provided the function is continuous in the observation for each mark and has a uniform polynomial growth bound.
\end{lemma}
\textit{Proof.}
Represent the recursion by the log integral of one marked potential on a cascade. For~\eqref{eq:channder} differentiate the Gaussian covariance between any two sampled inputs on the tree. The diagonal covariance is fixed at $I$ by including the independent final Gaussian. The cross contribution in differentiation of the log normalizer is minus one half the inner product of the covariance difference with the post-tilt two-replica gradient moment. The tilted ancestry distribution is unchanged. One may first discretize the final Gaussian by taking the average of a large number of independent copies at each leaf. Two samples hit the same final copy with probability $O(1/\text{number of copies})$ by boundedness of the potential. Passing to the limit gives the identity, also for singular covariances by continuity along the segment. Gaussian differentiation on a countable tree follows by renormalizing finite leaf truncations with omitted mass tending to zero and using the bounded integrands and derivatives.
We detail the continuity argument, as it justifies using a synchronized path with arbitrarily many levels. Restore $b=1$ or $2$ independent observations.
Let $L_j=\exp\{\sum_{i=1}^b h_{\theta_i}(X_i^j)\}$ and
$Z=\langle L_1\rangle_-$, with brackets averaging the old replicas and
the fresh independent final Gaussian variables. For a test $f$ of $m$
restored replicas the expectation is
\[
 \E\left[Z^{-m}\left\langle f\prod_{j=1}^m L_j\right\rangle_-\right].
\]
All replicas share the fresh row disorder, including each mark. Only the
final Gaussian variables are resampled separately within each row.
The common normalizer $Z$ lies between fixed positive constants. Approximate its logarithm or its fixed inverse powers uniformly by polynomials. Each term after expanding the powers is an average over finitely many old replicas. Conditional on these replicas the new Gaussian inputs have covariance $I$ on each diagonal, independent between different new observations, with off-diagonal block
\[
           t R_{jk}+(1-t)q^0(\rho_{jk}).
\]
All entries of these covariance arrays have limits in distribution. For any continuous test of finitely many old overlaps and new inputs, bounded or of at most polynomial growth in the inputs, the expectation therefore passes to the limiting array, integrating independent row marks afterwards. Polynomial tails are uniformly controlled by the marginal Gaussian moments before insertion and bounded reweighting. Here only the variables of the new rows are tested. This proves convergence of the inserted log normalizers and of the reweighted replica tests, the latter divided by the appropriate power of a \emph{common} normalizer.

The identical argument on a cascade for step paths approaching $c$ proves convergence of the corresponding tilted expectations. For this argument one can include any continuous test of the underlying $v_{jk}$ by refining the finite tree. The Gaussian blocks converge because the $v_{jk}$ have uniform marginal. Thus $p_{\rm d}$ and $\Phi$ have unique limits. Testing against arbitrary continuous functions of $v_{12}$ shows uniqueness of the $L^1$ limit of $p_c$ by compactness of bounded increasing paths. A plateau can be preserved under step approximation, so the response is constant almost everywhere there. These facts prove the asserted extensions and also justify the endpoint differentiation above.

In particular the limiting array from a deleted system, with the missing observations restored, can be computed on increasingly fine cascades using the path of the deleted system. By the cascade identity the reweighting leaves the entire old overlap law unchanged in this calculation. The finite-dimensional spin and ancestry arrays in this step can be approximated by grid lookups on the same cascade as the restored covariance, since both are functions of $v_{jk}$. Thus the full system has that same limiting law. Ordered paths with a given law under a uniform variable agree almost everywhere by their scalar quantiles, proving equality of paths. The expected change in log integral for one observation is the claimed recursion value.

It remains to identify sample averages, since the responses in the tangential equation below are calculated from the same sample that chose the frames. Given any bounded continuous test of the overlap array, use exchangeability of the observations. A first moment of an entry of $P_{12}$ uses one restored observation. Its second moment uses two distinct restored observations up to an $O(1/M)$ error. In the cascade calculation the two observation trees have independent tilted transitions conditional on the genealogy, because the potential is additive and both the increments and the marks are independent. Thus the two moments give respectively the entry of $p_c(v_{12})$ and its square against the same test. This matrix is a measurable function of the limiting observed pair $(q(v_{12}),\rho^0(v_{12}))$. Indeed $c$ is determined by the pair and $p_c$ is constant on its plateaus. More explicitly, $\tr q(s)+\rho^0(s)$ separates the ordered pairs. Use a generalized inverse of this scalar function, with the constant value on each level interval. Nontrivial level intervals are countable, and endpoints can be ignored under the uniform law. The first moment identity extends from continuous overlap tests to the bounded measurable prediction by $L^1$ approximation under the overlap law, since the gradient entries are bounded. Subtract twice the resulting cross moment from the sum of the second moments. This proves zero conditional variance and~\eqref{eq:gradmoment}. For diagonal and one-replica tests the two rows give the product of the one-row averages, independently of the genealogy. This proves the remaining assertions.\fin

\subsection{The noncommuting overlap equation}\label{sec:frametangent}
The next identity is the main reason for using an exact frame constraint. It also fixes the signs of the two sides of the interpolation.

\begin{lemma}[Tangent equation]\label{lem:frametangent}
For any limiting system in Lemma~\ref{lem:obsframe} put
\[
        a=(1-t)a^0+t\alpha p_c,\qquad c=(1-t)q^0+tq.
\]
Then $q=\widehat q(a)$. In particular $(q,a)$ is a supporting pair.
\end{lemma}
\textit{Proof.}
Hold a second replica frame $U_2$ fixed. At $U=U_1$ take the horizontal tangent field
\[
       (I-UU^\top/N)U_2 H=P^\perp U_2 H
\]
for any real $r\times r$ matrix $H$. Its divergence for uniform measure is $-(N-r)\tr(R_{12}H)$. Indeed the induced Riemannian volume is invariant. Directions $U\Omega$ with $\Omega$ skew-symmetric leave the projector unchanged to first order. For the other directions use an orthonormal basis of matrices $w e_j^\top$ with $w$ ranging over a basis orthogonal to the columns of $U$. Differentiating the projector in these directions gives the stated trace.

Use a smooth bounded test $f$ of $R_{12}$ and the finite ancestry label. Integrate the divergence against the two-replica weights. The directional derivative of $f$ is bounded at fixed $H$ and is negligible after division by $N$. With $F_1$ the ambient gradient of $H_t$ at the first frame, varying only the spin variable, the identity for all $H$ is
\[
    \E\langle f R_{12}\rangle
       = \E\langle f F_1^\top P^\perp U_2/N\rangle+o(1).
\]
The perturbation contributes $O(N^{2b-1})$ after Gaussian integration by parts. The derivative of $K$ in that direction is bounded uniformly on the constraints because the overlap derivative is bounded. This calculation can also be done first at finite truncation.

The observation part of $F_1$ is
$\sqrt{t/N}\sum_i g_i\nabla h_{\theta_i}(X_i^1)^\top$. Integrate by parts in $g_i$. Both the second derivative of $h$ and differentiation of the first replica's own weight give zero, since $U_1^\top P^\perp=0$. Differentiation of the second weight gives the product $t(M/N)P_{12}(I-R_{21}R_{12})$. The denominator contributes minus twice the corresponding expression with the added replica $3$ and $R_{32}-R_{31}R_{12}$ in place of $I-R_{21}R_{12}$. The linear field gives the same products with $(1-t)a^0(\rho_{1j})$ in place of $t(M/N)P_{1j}$. Thus in the limit, using path subscripts $ij$ for evaluation at $v_{ij}$,
\[
       \E f q_{12}=\E f\left[
         a_{12}(I-q_{12}^2)-2a_{13}(q_{32}-q_{31}q_{12})\right].
\]

Condition now on $v_{12}=s$. Formula~\eqref{eq:tree3} gives for the right-hand side inside this conditional test
\begin{align*}
    a_s(I-q_s^2)&-\int_0^s a_v(q_v-q_vq_s)\dd v
             -s a_s(q_s-q_s^2)\\
       &-\int_s^1\{a_v(q_s-q_v q_s)+a_s(q_v-q_s^2)\}\,\dd v .
\end{align*}
This is constant on any joint plateau of $q,\rho^0$, since $a$ is constant there by Lemma~\ref{lem:obsframe} and the three terms with moving lengths cancel there. The first integrand on the plateau is $a(q-q^2)$ and the last is $2a(q-q^2)$. Measurability follows by the same generalized inverse as in the preceding lemma. Thus the tests really do imply that this expression equals $q_s$ almost everywhere. Right continuity gives equality at every $s<1$.
Collect terms without rearranging matrix products. We obtain~\eqref{eq:matrixordered} with
\[
       B_s=I+s a_s+\int_s^1 a_v\,\dd v-\int_0^1 a_v q_v\,\dd v .
\]
At this stage $B_s$ is not assumed symmetric. At the endpoint,
$B_*q_*=a_*-\int_0^1 a_v q_v\,\dd v=B_*-I$, hence $B_* C_*=I$ and $I-q_*\succ0$. Since $\dd B_s=s\,\dd a_s$ and $\dd C_s=-s\,\dd q_s$, the product rule applied to~\eqref{eq:matrixordered} gives
\[
       B_{s-}\,\dd q_s=\dd a_s\,C_s,\qquad
       \dd(B_s C_s)=s\,\dd a_s C_s-s B_{s-}\,\dd q_s=0 .
\]
Here the left and right values are essential at jumps. Thus $B_s=C_s^{-1}$ throughout, in particular $\ell=B_0\succ0$. At zero the equation gives $B_0 q_0=a_0 C_0$. Lemma~\ref{lem:matrices} proves the assertion.\fin

\subsection{Inserting one ambient coordinate}\label{sec:framedim}

Work at $t=1$ with a fixed cascade grid. Let $\mat$ be the matrix with rows $g_i^\top$. Write $D_N(M)$ for the expected log integral with perturbation, at fixed amplitudes. It differs from $\E\log Z_{N,M}$ by $o(N)$ uniformly. In this subsection all convergence along refinements is at the given amplitudes.

\begin{lemma}[Increment on a frame]\label{lem:frameinc}
Along the refinements of Lemma~\ref{lem:obsframe} at $t=1$,
\[
       \liminf \{D_{N+1}(M)-D_N(M)\}\ge A(q).
\]
The difference is bounded below uniformly for $M/N$ in a compact positive interval, for all large $N$ and all amplitudes.
\end{lemma}
\textit{Proof.}
A uniform frame in dimension $N+1$ can be written using an independent old frame and a column $z\in\R^r$ as
\[
         \begin{pmatrix}
            \sqrt{(N+1)/N}\ U (I-zz^\top/(N+1))^{1/2}\\ z^\top
         \end{pmatrix}.
\]
Indeed the bottom row is distributed as the first $r$ coordinates of a uniform point on the sphere of radius $\sqrt{N+1}$, and conditioning on it fixes the top Gram. Its density converges to the standard Gaussian density uniformly on every fixed ball. Restrict $\|z\|\le R$ with $R\ge1$ fixed, for a lower bound. The perturbation of the new system can be replaced in expected log integral by the old one at cost $O_R(N^{2b-1})$, using Gaussian interpolation. All overlaps change by $O_R(N^{-1})$ under this embedding, and the covariance kernel in Lemma~\ref{lem:treeframes} has a uniform Lipschitz bound.

Let $x_i=U^\top g_i/\sqrt N$ and $h_i=h_{\theta_i}$. The new inputs are
$(I-zz^\top/(N+1))^{1/2}x_i+w_i z/\sqrt{N+1}$ for independent standard normals $w_i$. With respect to the old normalized measure set
\[
  W_N=\frac1{\sqrt{N+1}}\sum_{i\le M}w_i\nabla h_i(x_i),\qquad
  K_N=\frac1{N+1}\sum_{i\le M}\left[\nabla h_i(x_i)x_i^\top-\nabla^2h_i(x_i)\right].
\]
Uniformly for $\|z\|\le R$ the log-weight increment from the observations is
\begin{equation}\label{eq:frameexpansion}
                  z^\top W_N-\tfrac12 z^\top K_N z+o(1)
\end{equation}
in probability under disorder and a draw from the old measure. Indeed the Hessian term with $w_i^2-1$ has conditional second moment $O_R(1/N)$ by independence. The remaining remainders are $o(1)$ by the bounded third derivatives,
$\sum\|x_i\|^2\le r\|\mat\|_{\op}^2$ and Gaussian moments of $w$. For example the sum of cubes of the changes is bounded by $C_R(\|\mat\|_{\op}^3/N^3+\sum |w_i|^3/N^{3/2})$.

These estimates may be used inside the expected log ratio. After subtracting $z^\top W_N$, both exact and approximate exponents have absolute value bounded by
\[
          C_R(1+\|\mat\|_{\op}/\sqrt N+\|w\|^2/N)
\]
by a first-order bound on the old-input shift and a Hessian bound on the fresh term. Also $W_N$ is conditionally Gaussian given the entire old disorder, including all marks, and the old frame. Its covariance is bounded, since the new coordinates $w_i$ are independent standard normals under this conditioning. Thus the exponentials have bounded moments of each fixed order for large $N$, and the integrated weights differ by $o(1)$ in mean. The logarithms have uniformly bounded second moments by Jensen for the negative part, averaging also over $z$ in the ball with its renormalized Gaussian measure. This proves the log comparison, gives the uniform lower bound by taking $R=1$, and allows replacement of the last-row density by $\gamma_r$ on the ball.
Now $a=\alpha p_q$ and write $a_{\rm d}=\alpha p_{\rm d}(q)$. The covariance blocks of the $W_N$ replicas conditional on the old disorder and replicas are $MP_{jk}/(N+1)$. They converge by~\eqref{eq:gradmoment} to $a(v_{jk})$ off the diagonal and $a_{\rm d}$ on it. The one-replica assertion of Lemma~\ref{lem:obsframe} makes $K_N$ converge in mean square to a constant. Gaussian integration by parts in $g_i$ identifies it as
\[
        a_{\rm d}-\int_0^1 a_s q_s\,\dd s
                       =\beta-I+a_{\rm d}-a_* .
\]
Indeed in $\nabla h_i(x_i)x_i^\top$ the derivative of the gradient cancels the Hessian, the derivative of the first weight gives its gradient outer product and the denominator gives the negative cross product of the first and second gradients multiplied \emph{on the right} by $R_{21}$. Use~\eqref{eq:spherebeta} for the last equality. We can therefore also replace $K_N$ by this matrix in~\eqref{eq:frameexpansion}.

For fixed $R$ the resulting expected log integral converges to its calculation on increasingly fine cascades with off-diagonal path $a$ and diagonal $a_{\rm d}$. More explicitly, for finitely many old replicas the joint law of their $W_N$ converges by the covariance calculation. Thus the random integral of any bounded continuous function of $W_N$ against the old measure converges in law to the corresponding limit of cascade integrals, by all integer moments on a compact interval. In the cascade calculation, conditionally on the leaf, integrate the additional independent Gaussian of covariance $a_{\rm d}-a_*\succeq0$ separately per replica. The function needed before that integration is the integral over the ball of the exponential in~\eqref{eq:frameexpansion} with the constant matrix. Truncate this function from above and pass to expected logs using the same moment bounds on both sides. For instance its value has a positive uniform lower bound by symmetry and Jensen on the ball. The additional independent Gaussian then exactly cancels the contribution of $a_{\rm d}-a_*$ in the quadratic. We are left with the integral in~\eqref{eq:spinintegral} with $b=\beta$ and $\|z\|\le R$.

We verify removal of the cutoff uniformly on these grids. Use the step approximations of $a$ specified after~\eqref{eq:spinintegral}, keeping the last value $a_*$. The precision at the root stays uniformly positive since $\beta-a_*+\bar a=\ell\succ0$. At a leaf with field $w$ the loss in the log integrand is
\[
          -\log\PP\{\|\mathcal N(\beta^{-1}w,\beta^{-1})\|\le R\}.
\]
The loss in the expected log integral is bounded by the average of this loss under the unrestricted tilted tree, by Jensen applied conditionally at each positive mass. In detail, if $F$ is the log value and $\Delta$ its loss at a node, the loss one level higher is $-s^{-1}\log\E_{\rm tilt}\exp(-s\Delta)\le\E_{\rm tilt}\Delta$. Only the fractional moment at $s$ has to exist. This follows from $B_{s-}=B_s-s\Delta a_s\succ0$, even for singular increments. The root average uses no tilt. Under that tilt the terminal field has a centered Gaussian law with bounded covariance uniformly in the grid. In fact at a level $s$ with incoming field $w_-$ and new covariance $\Delta a_s$, the conditional Gaussian increment is tilted by the exponential of $s w^\top B_s^{-1} w/2$. Completing the square, $B_s^{-1}w$ has conditional mean $B_{s-}^{-1} w_-$ and conditional covariance $(B_{s-}^{-1}-B_s^{-1})/s$. If $B_{s-},B_s\succeq cI$, the latter is bounded in trace by $c^{-2}\tr(\Delta a_s)$ by integration of the inverse derivative along their line segment. The root contributes bounded covariance as well. The displayed loss is bounded for $R\ge1$ by $C(1+\|w\|^2)$ and tends to zero uniformly on compact sets. This proves uniform removal. The limiting lower bound is therefore $L(a,\beta)=A(q)$ by Lemmas~\ref{lem:matrices} and~\ref{lem:frametangent}, with no endpoint law of the larger system needed.\fin

\subsection{Matching the two bounds}\label{sec:frameinterp}
\textit{Proof of Theorem~\ref{th:matrixpressure}.}
First keep the smoothness assumption. For the lower bound we average the integer row counts so that just one inserted coordinate suffices. Put $m_N(v)=2+\lfloor\alpha N+v\rfloor$ and
\[
                D_N^*=\E_x\int_0^1 D_N(m_N(v))\,\dd v
\]
where $x$ denotes the amplitudes. In $D_{N+1}^*-D_N^*$ insert the rows at dimension $N$ before inserting the coordinate at the larger row count. There are finitely many possible counts at a given $N$, with a bounded number of insertions depending only on $\alpha$. From any subsequence select the refinements of Lemma~\ref{lem:treeframes} including all intermediate counts and their one- and two-row deletions. For almost every $x$, on every further joint array-convergent refinement, the paths at dimension $N$ for all the counts used in the telescoping sum agree by Lemma~\ref{lem:obsframe}. Call the common path $q$ on this refinement. The row increments are $\Phi(q)+o(1)$ each with total multiplicity averaging to \emph{exactly} $\alpha$ in $v$. The coordinate increment has lower limit at least $A(q)$ by Lemma~\ref{lem:frameinc}. Thus the lower limit before averaging in $x$ is at least
$\inf_{q\in\mathcal Q}\{A(q)+\alpha\Phi(q)\}$, since a refinement violating this would itself have a convergent refinement. The row increments are bounded and the coordinate increments uniformly bounded below. Fatou and telescoping prove the lower bound. The perturbation and changes of $o(N)$ rows disappear after normalization.

For the upper bound fix $J\ge2$ and take equal grid lengths $1/J$. Minimize $A+\alpha\Phi$ on the compact set of paths on this grid. A minimizer $q^0$ exists by~\eqref{eq:dualA} and continuity of $\Phi$, and has finite cost since zero is available. Put $a^0=\alpha p_{q^0}$ on the same grid. By the directional derivative~\eqref{eq:channder} and convexity of $A$,
\[
 A(q)-\tfrac12\langle a^0,q\rangle
       \ge A(q^0)-\tfrac12\langle a^0,q^0\rangle
\]
for every path on this grid. Use $q=\widehat q(a^0)$, which is on the same grid, to see that $(q^0,a^0)$ is a supporting pair. In fact the optimizer of this last convex problem is unique by the second derivative in Lemma~\ref{lem:matrices}, since $\bar h=0$ and $T_s h=0$ almost everywhere imply $h=0$ almost everywhere. Thus $q^0=\widehat q(a^0)$.

Use~\eqref{eq:matrixinterp} and let $F_N(t)$ be the expected log integral divided by $N$ at fixed amplitudes. Gaussian differentiation gives
\begin{equation}\label{eq:framederivative}
  2 F_N'(t)=\langle a^0,q^0\rangle-
  \E\left\langle(R_{12}-q^0(\rho_{12})):
       \left(\tfrac MN P_{12}-a^0(\rho_{12})\right)\right\rangle .
\end{equation}
The total covariance of a single observation stays $I$. As in~\eqref{eq:channder}, one may average independent final copies before differentiation, so the same-replica terms cancel. The spin diagonal is canceled by the explicit constant, and the product of the two trial terms has the indicated integral by the ancestry law.

Apply the simultaneous selection of Lemma~\ref{lem:treeframes} to the full system and the two deletions from every subsequence. For almost every $(x,t)$ with $0<t<1$, every further joint array limit identifies the last expectation in~\eqref{eq:framederivative} as
\[
             \langle q-q^0,\alpha p_c-a^0\rangle
                 =t^{-1}\langle q-q^0,a-a^0\rangle\ge0.
\]
Here the supporting pair for $a=(1-t)a^0+t\alpha p_c$ is from the tangent equation. All terms in the expectation in~\eqref{eq:framederivative} are uniformly bounded. Thus its lower limit after averaging in time and amplitudes is nonnegative. The perturbation can be removed at both endpoints. At zero the independent row and frame recursions add on the common tree, giving an upper limit at most $\alpha\Phi(q^0)+S(a^0)$ by~\eqref{eq:linearspin}. At one the unperturbed pressure is the desired one. Integration proves the upper bound $A(q^0)+\alpha\Phi(q^0)$.
For any $q\in\mathcal Q$ take the value at the left endpoint of each grid interval. This can only decrease $A$ by~\eqref{eq:dualA}. The integral of the operator norm error is at most $r/J$ by monotonicity and telescoping traces. Lemma~\ref{lem:obsframe} proves the grid bound and identifies the two infima. Uniform approximation of the potentials by smooth convolution preserves the Lipschitz constant and gives uniform approximation of both normalized log integrals and recursions. Finally bounded differences in the independent marked input rows gives exponential concentration at fixed tolerance and almost sure convergence. This proves Theorem~\ref{th:matrixpressure}.\fin

For numerical approximation the grid minimum can be restricted to
\begin{equation}\label{eq:presscompact}
                 I-q_*\succeq (1+2\alpha L^2)^{-1}I .
\end{equation}
Indeed the smooth grid minimum has $q^0=\widehat q(a^0)$ and $\|a_s^0\|_{\op}\le\alpha L^2$. Use $\|\int_0^1 a_s q_s\,\dd s\|_{\op}\le\sup_s\|a_s\|_{\op}$ in~\eqref{eq:spherebeta} and pass to a convergent subsequence under mollification. Thus only a compact optimization of continuous functions is needed at each prescribed precision.

\section{Marked laws and their costs}\label{sec:bothprices}

Let $\theta$ be an independent Euclidean mark of fixed law with finite second
moment. Each row has its own iid mark, observed when choosing the frame.
Write $\nu$ for a proposed law of $(\theta,Z)$ with this marginal and
finite second moment. We first characterize possible weak limits with
a Gaussian matrix independent of the marks. The teacher enters later.

A schedule $S$ is a continuous increasing positive semidefinite matrix path from zero to $I$ on $[0,1]$. Increasing means nondecreasing in Loewner order. Use a continuous centered Gaussian process $B$ from zero with independent increments of covariance $\dd S$, and its past filtration enlarged at time zero by the mark and an independent atomless seed. One may parameterize by $\tr S_t=rt$, since intervals with no progress reveal nothing. A price $K$ is a continuous increasing path of positive definite matrices. Define
\begin{align}
  V(S,K)&=\int_0^1 K_t:\dd S_t,\nonumber\\
  C_{S,K}(D)&=K_0:M(D)+\int_0^1
       M(D-\E[D\mid\mathscr F_t]):\dd K_t,\label{eq:twoprices}\\
  I_{S,K}(\nu)&=\inf\{C_{S,K}(D):\Law(\theta,B_1+uD)=\nu\}.\nonumber
\end{align}
The infimum runs over square integrable terminal random vectors. It is finite for any law of finite second moment, since the seed allows conditional sampling given the mark. We call a price \emph{compatible} with a piecewise linear schedule if
\begin{equation}\label{eq:priceflow}
             K_t^{-1}=C+\int_t^1\lambda(s)\,\dd S_s
\end{equation}
for $C\succ0$ and a nonnegative nondecreasing step function $\lambda$. The same scalar $\lambda$ must apply to all columns. More precisely $\dd K=\lambda K\,\dd S\,K$, so the increase of $v^\top K v$ uses the covariance in direction $Kv$.

\begin{theorem}[Feasibility at a fixed mark law]\label{th:bothtests}
Almost surely the possible weak limits of empirical laws of
$(\theta_i,Q^\top x_i)$ over $Q\in\st(d,r)$ are exactly those satisfying
\[
 I_{S,K}(\nu)\le V(S,K)
 \quad\text{for every piecewise linear schedule and compatible price}.
\]
Each such law can be approached along the full sequence. Each test takes
its own infimum. With $S_t=tI$, $K_t=I$ the cost bound in particular gives
a common second moment bound.
\end{theorem}

\subsection{Transport cost for a specified price}\label{sec:singleprice}

We record three facts about~\eqref{eq:twoprices}. They hold also when $S_0=F$ for $0\preceq F\preceq I$, with $B_0\sim\N(0,F)$ observed initially independently of the subsequent increments and seed. In this convention $\dd S$ in the budget gives no mass to $F$.

First, writing $P_t$ for conditional projection in $L^2$, $C_{S,K}$ is the squared Hilbert norm obtained by weighting orthogonal prediction increments by $K$ at their dates, starting with $P_0 D$ at price $K_0$. This follows by summation by parts, approximating prices by steps. In particular a uniform change $\delta$ in operator norm of the prices changes the cost by at most $\delta\,\E\|D\|^2$. The Brownian martingales have continuous versions on the trace clock. One can also see mean-square continuity directly by approximating the terminal variable by bounded continuous functions of finitely many observations and the seed.
Second, the cost to fit a law is convex in that law by mixing with the initial seed. It is lower semicontinuous for weak convergence, with a correction for escaping second moments. More precisely, let $S^{(n)}\to S$ uniformly, $\nu_n\Rightarrow\nu$, and suppose
\[
          \int zz^\top\dd\nu_n\to\int zz^\top\dd\nu+E .
\]
Then
\begin{equation}\label{eq:matrixlost}
      \liminf_n I_{S^{(n)},K}(\nu_n)
                  \ \ge\ I_{S,K}(\nu)+u^{-2} K_0:E .
\end{equation}
Use near minimizers and keep the Gaussian inputs at any finite time grid, the corresponding conditional means of $D$, and the output. All these variables have bounded second moments. Along a weak limit, each Gaussian increment remains independent of all information retained through the preceding date. Keep the initial mark with its fixed law and simulate the other limiting variables by successive conditional sampling with an initial seed. The limiting predictors are then available, though the extra coins may improve them. The matrix of second moments of $D$ loses precisely $E/u^2$, since cross terms with the final Gaussian pass to the limit by truncation. Apply lower semicontinuity to the remaining squared residuals with positive semidefinite price increments. The simulated variables can be used with the continuous process at the grid points. The uniform step approximation bound for prices proves~\eqref{eq:matrixlost} on refining the grid. Bounded costs already bound second moments since $K_0\succ0$, which also proves the weak lower semicontinuity assertion without assuming their convergence.

Third, for a fixed positive price the condition $I_{S,K}(\nu)\le b$ is equivalent to
\begin{equation}\label{eq:singlelaw}
  \nu(H)\le\sup_D\{\E H(\theta,B_1+uD)-\tfrac12 u^2(C_{S,K}(D)-b)\}
                          \quad\text{for every bounded Lipschitz }H .
\end{equation}
Indeed separate the point $(\nu,b)$ from the closed convex epigraph in the topology of bounded Lipschitz averages and real cost. For bounded cost ranges the set of laws is tight, so closedness here follows from the sequential assertion just proved. The separating cost coefficient must be nonzero, since every law of finite second moment is in the domain. Rescale the separator. The reverse implication from a feasible cost to the tests follows by approximation of the infimum.
\subsection{Cooling the vector formula}\label{sec:coolframe}

For a bounded Lipschitz test $H(\theta,z)$ write $P(H)$ for the limiting
log integral per row, with exponent the sum of $H$ over the observations.
It is the value of~\eqref{eq:matrixpressure} divided by $\alpha$. Let
$G(H)$ denote the limiting maximum of the empirical average. It exists and
\[
 G(H)=\lim_{\beta\to\infty}P(\beta H)/\beta .
\]
Indeed an $\eta$-net in the Stiefel manifold has size at most
$(1+2\sqrt r/\eta)^{dr}$ by packing. All balls of the same radius have
equal Haar mass and the empirical average is Lipschitz in the frame with
constant at most $\operatorname{Lip}(H)\|X\|_{\op}/\sqrt n$, bounded
almost surely eventually. Integrating over one ball at a maximizer bounds
the limiting gap by $O(\eta)+O(\log(1+2\sqrt r/\eta)/\beta)$.
Take the inverse temperature large before taking $\eta$ small.

We claim that
\begin{equation}\label{eq:matrixzerotemp}
 G(H)=\inf_{S,K}
  \left\{\tfrac12u^2 V(S,K)+
       \sup_D\left[\E H(\theta,B_1+uD)-\tfrac12u^2 C_{S,K}(D)\right]\right\}.
\end{equation}
Use the schedules and prices in Theorem~\ref{th:bothtests}.

On an interval of Gaussian covariance $A\,\dd t$ and constant coefficient $\lambda\ge0$, the log moment at mass $\lambda$ is the supremum with additional drift $\lambda A v_t\,\dd t$ and cost $\lambda v_t^\top A v_t\,\dd t/2$. The drift control $v$ is progressive. To verify this, convolve the terminal Lipschitz function smoothly. Its backward log Gaussian moment $h$ has spatial gradient bounded by the Lipschitz constant, and solves
\[
                h_t+\tfrac12 A:\nabla^2 h+
                      \tfrac{\lambda}2(\nabla h)^\top A\nabla h=0 .
\]
It\^o's formula and completing the square give the upper bound and equality at the feedback $v=\nabla h$. For the mollified function the gradient is Lipschitz at fixed parameters by differentiating the Gaussian integral, so the feedback equation has a solution, including for singular $A$. Remove the mollification uniformly and compose across intervals. A final shift $z$ known at time one with cost $z^\top C^{-1}z/2$ is allowed by taking the terminal supremum over $z$ before this recursion. Both operations preserve the spatial Lipschitz bound. The initial mark can be integrated afterwards by conditional optimization, or by quantizing the mark on compact sets and using boundedness off them.

For any such schedule, the operator taking the controls and the terminal shift to
$\int\lambda\,\dd S\,v+z$ has product with its adjoint equal to
$C+\int\lambda\,\dd S_t\,P_t$ in the Hilbert norm given by twice the cost.
Here the price has terminal value $C^{-1}$. In fact the adjoint sends
$D$ to the conditional predictions $P_t D$ and the terminal component
$CD$. Null control directions are quotiented out. The product is bounded
below by $C\succ0$, so the minimum squared norm to reach $uD$ is the
quadratic form of its inverse at $uD$. On the initial subspace the product
acts by $K_0^{-1}$. On an increment of the nested projections at time $s$
only $P_t$ with $t\ge s$ act, giving $K_s^{-1}$. More explicitly, replace
the integral by finite sums on a time grid. The successive orthogonal
differences diagonalize the grid projections and commute with all constant
matrix multipliers. Their blocks converge to the stated weights uniformly,
since $\lambda\,\dd S$ has a bounded piecewise constant density. The operator
error tends to zero by the same bound on the total mass in a grid interval
applied to the orthogonal differences on any common refinement. The inverses
therefore converge as well. Thus the minimum cost is $u^2 C_{S,K}(D)/2$.
No simultaneous diagonalization of the matrix weights is needed.

\lead{From logarithmic masses to prices.}
On a step path $q$ with $q_*\prec I$, draw straight covariance segments $A_j=q_j-q_{j-1}$ with $q_{-1}=0$, followed by $I-q_*$. Use coefficient $\lambda=\beta s_j$ on the $j$th segment, and $\beta$ on the last one. The lengths in the new time parameter are arbitrary positive numbers summing to one. By the preceding calculation the recursion divided by $\beta$ with terminal reward $\beta h_\theta$ is the drift problem for $h_\theta$ with these coefficients and \emph{no} terminal shift. At a fraction $x$ through segment $j$ before the last, let
\[
 R_j(x)= I-q_*+\sum_{i>j}s_i A_i+(1-x)s_j A_j ,
\]
where the sum is over the other preterminal segments. The cost is
\begin{equation}\label{eq:coolcost}
           2A(q)=\log\det(I-q_*)+
                  \sum_j\int_0^1 R_j(x)^{-1}:A_j\,\dd x .
\end{equation}
This is the log determinant difference at each jump divided by $s_j$, with the root term at zero. It follows by summation by parts in the displayed definition of $A$.

For the lower bound on the cooled value, use a grid minimizer of the pressure at inverse temperature $\beta\ge1$ with~\eqref{eq:presscompact} for Lipschitz constant $\beta L$. Allow a terminal shift with $C=I/\beta$. This increases the control value by at most $L^2/(2\beta)$. Before the last segment, the price in~\eqref{eq:priceflow} is at most $(\beta R_j(x))^{-1}$. On the last segment the integral against the covariance equals $\beta^{-1}\log\det(I+\beta^2(I-q_*))$. Thus
\[
 V(S,K)\le 2A(q)/\beta+
       r\beta^{-1}\{\log(1+2\alpha\beta^2L^2)+\log(1+\beta^2)\}.
\]
This comparison is uniform over grid sizes. Take their infimum then let $\beta$ increase.

For the other bound fix an arbitrary schedule, step coefficient $\lambda$ and $C\succ0$. Refine the segments to make $\lambda$ constant on each. Replace all their covariance increments by $T_\beta A_j T_\beta$ with $T_\beta=(I-C/\beta)^{1/2}$ and append a final increment $C/\beta$. For large $\beta$ these are the increments of an admissible path with masses $\lambda_j/\beta$ and last mass one, combining ties and using a zero root if needed. Keep the original segments when evaluating both terms. Equal-mass log moments compose by adding covariances. The determinant differences telescope at a common positive mass, and at zero the inverse price is constant. Before the last segment $\beta R_j(x)$ converges uniformly to the right side of~\eqref{eq:priceflow}. The log determinant of $C/\beta$ costs $o(1)$ after division by $\beta$. On the last segment deleting the Gaussian noise costs at most $L\sqrt{\tr C/\beta}$, leaving exactly the terminal quadratic shift at price $C^{-1}$ by Cauchy--Schwarz. The preceding log moments at the fixed masses $\lambda_j$ converge under Gaussian coupling of the increments. Indeed for bounded Lipschitz terminal functions the change is uniform in the starting point by the Lipschitz bound on the bounded exponential and the lower bound on its average. This proves the upper bound and~\eqref{eq:matrixzerotemp}.\fin
\subsection{Recovering the full law at fixed marks}\label{sec:fixedpart}

\textit{Proof of Theorem~\ref{th:bothtests}.}
By~\eqref{eq:singlelaw} and~\eqref{eq:matrixzerotemp}, the price inequalities
are equivalent to $\nu(H)\le G(H)$ for all bounded Lipschitz $H$.
Necessity follows by taking weak limits. Almost surely the empirical mark
marginals converge weakly to their common law by bounded concentration on a
countable convergence-determining class. The empirical second moment of the
scores is at most $r\|X\|_{\op}^2/n$, bounded almost surely along the sequence.
Consequently the joint empirical laws are tight. Each weak limit has finite
second moment by the fixed mark marginal and lower semicontinuity of the
score moment. For simultaneous assertions
use a countable family of bounded Lipschitz functions dense on compact
sets with fixed bounds on the sup norm and Lipschitz constant, and
include rational linear combinations. On the probability-one event
of convergence for this family, tightness and the common bounds give
the maximum tests for all bounded Lipschitz functions. Convergence of the
log integrals extends to all real combinations in any finite family
from the countable set by the uniform Lipschitz estimate in the coefficients.

For the unmarked scalar problem \citet[Proposition~7.1 and Section~7.2]{fusohnscalar}
use a common curvature bound to obtain differentiability and large deviations.
We work directly with the marked recursion and a penalized tilt.
To prove sufficiency take a finite vector $F$ of such tests and put
$\Lambda(h)=P(h^\top F)$. This is convex by its representation as a limit.
It is also differentiable. In a step recursion at fixed path the final
reward is linear in $h$. In any coefficient direction with terminal test
$f$, the second derivative plus the square of the first derivative is
bounded above by $\|f\|_\infty^2$ at each earlier step. Indeed the second
derivative of a log moment is the tilted mean of the second derivative
plus the mass times the tilted variance of the first derivative. Each
mass lies in $[0,1]$. Average over the mark and subtract a common quadratic
in $h$ to get concavity for every path. The infimum preserves this
concavity. Together with convexity of $\Lambda$ this implies differentiability.

Write $y=\nu(F)$. The maximum tests give
$\lim_{t\to\infty}\Lambda(ta)/t\ge a^\top y$ for all unit $a$.
We give a direct way to
choose a finite tilt even when $y$ is on the boundary. Put
$f(h)=\Lambda(h)-h^\top y$. Since $f$ is convex with $f(0)=0$, the
functions $f(ta)/t$ increase in $t>0$ for every $a$. Given $\delta>0$,
the open sets on which $f(ta)/t>-\delta/4$ increase to cover the unit
sphere. By compactness some $t=R$ works throughout. Minimize
\[
 f(h)+\frac{\delta}{4R}\|h\|^2
       \quad\text{over }\|h\|\le R.
\]
The value at zero is zero and all boundary values are positive.
At an interior minimizer $h_\delta$, the first order condition gives
$\|\nabla\Lambda(h_\delta)-y\|=\delta\|h_\delta\|/(2R)<\delta/2$.

For fixed $\delta$ tilt the finite frame measure by the exponential
of the sum of $h_\delta^\top F$. Under the tilt the empirical averages
concentrate at $\nabla\Lambda(h_\delta)$. For each coordinate apply
exponential Markov with a sufficiently small fixed positive or negative
increment of that coefficient and use differentiability and convergence
of the two log integrals. Hence every neighborhood of $y$ contains a
realizable vector for all sufficiently large dimensions. Passing through
increasing finite test families gives weak convergence to the prescribed
law. The event used here did not depend on the law.\fin

\subsection{Trimming with the marks held fixed}
\begin{lemma}\label{lem:trimprojection}
Fix a typical triangular array of marks whose empirical measures converge
in $W_2$. If a law of finite second moment can be fitted weakly in
probability over the independent Gaussian rows, its minimum $W_2$ error
converges to zero almost surely over those rows.
\end{lemma}
\textit{Proof.}
Choose shrinking weak neighborhoods for which the probability of a fit
tends to one. There are deterministic radii increasing sufficiently
slowly that entries of the fitted joint sample outside the ball can be
deleted, losing $o(n)$ entries and leaving a normalized empirical law
converging in $W_2$ to the target. Indeed first fix continuity radii
where both the restricted masses and the bounded second moments converge,
and then take a diagonal sequence. This works for every successful fit
in the chosen neighborhoods.

The possible deletion sets number $\exp(o(n))$. For each set ask whether
the retained rows alone admit an appropriate fit, ignoring all deleted
Gaussian rows. The union of these events has probability tending to one.
Some deterministic set therefore has a retained-only event of probability
at least $\exp(-o(n))$. On this event select a near-minimizing frame using
only the retained rows, for instance from a countable dense family, with
an extra $1/n$ error. The deleted Gaussian rows are still independent and
fresh. If there are $m$ deletions, their expected sum of squared projected
norms is $rm$. With conditional probability at least one half the sum is
at most $2rm$. The corresponding mark energies sum to $o(n)$ by uniform
integrability. Mixing couplings of each part to the target gives $o(1)$
total error with probability at least $\exp(-o(n))$.

The minimum error is $1/\sqrt n$-Lipschitz in the Gaussian matrix in
Frobenius norm by coupling identical row indices. A median bounded away
from zero on any subsequence would contradict the preceding lower bound
by Gaussian concentration. Concentration about the vanishing median gives
summable tails at each fixed tolerance.\fin

\section{Optimal empirical risk with several hidden directions}\label{sec:multierm}

The same calculation applies when the observations carry labels. In particular we obtain the variational value predicted in \citet[Conjecture~2.1]{mze}, with the control interpretation of the functional specified below. The scalar fitted-score version for bounded continuous rewards follows already from \citet[Theorem~1.6]{fusohnscalar}, even without a label moment assumption there. We also describe the set of joint laws itself. A support function alone would give its closed convex hull, which could lose the constraint that a single teacher overlap applies to the entire sample.

Let $W_*\in\st(d,k)$ be deterministic. With $x_i$ the Gaussian observations let $g_i=W_*^\top x_i$ and $y_i=\phi(g_i,\epsilon_i)$, with iid noise independent of the data matrix and a measurable link. Write $(G,Y)$ for a generic pair $(g_i,y_i)$ and suppose $\E |Y|^4<\infty$. Both $k$ and the number of fitted scores $r$ are fixed. Set
\[
  \mathcal R=\{R\in\R^{k\times r}:R^\top R\preceq I\},
           \qquad T_R=(I-R^\top R)^{1/2}.
\]
Use the unrestricted tests in Theorem~\ref{th:bothtests} with the pair $(G,Y)$ revealed at the outset, independently of the Gaussian process and seed. Denote by $\mathcal H$ the set of laws of $(G,Y,Z)$ passing these tests. More explicitly in each infimum defining $I_{S,K}$ require
\[
                       \Law(G,Y,B_1+uD)=\xi
\]
for the proposed law $\xi$. For $\xi\in\mathcal H$ write $\xi_R$ for the law of $(Y,R^\top G+T_R Z)$.

\begin{theorem}[Empirical risk and all feasible laws]\label{th:multierm}
Almost surely the following hold.
\begin{enumerate}
\item The set of all possible weak limits of the empirical laws of $(y_i,W^\top x_i)$, $W\in\st(d,r)$, is
\[
                   \mathcal F=\bigcup_{R\in\mathcal R}
                               \{\xi_R:\xi\in\mathcal H\}.
\]
Every such law can be approached along the full sequence in $W_2$. The same assertions with a fixed $R$ in the formula hold when requiring $W_*^\top W=R$ or $W_*^\top W\to R$. Without the overlap restriction a fit to a prescribed law uses only $(x_i,y_i)_{i\le n}$.
\item Suppose $h$ is continuous and
\[
         -c(1+|y|^2+\|z\|^2)\ \le\ h(y,z)\ \le\ c.
\]
Writing $v_h(R)=\max_{\xi\in\mathcal H}\xi_R(h)$, we have
\begin{equation}\label{eq:overlapsup}
 \sup_{R\in\mathcal R}\left|
 \max_{\substack{W\in\st(d,r)\\ W_*^\top W=R}}
         \frac1n\sum_i h(y_i,W^\top x_i)-v_h(R)\right|\longrightarrow 0 .
\end{equation}
The function $v_h$ is continuous. In particular the unrestricted limit is $\max_R v_h(R)$. Every limit point of the overlaps of asymptotic maximizers maximizes $v_h$. Along a subsequence of overlaps tending to $R$ the fresh expected score tends to
\[
                  \E h(Y,R^\top G+T_R Z_0)
             \quad\text{for independent }Z_0\sim\N(0,I_r).
\]
\end{enumerate}
\end{theorem}

For example take $h$ to be minus the squared error of a fixed-width neural network with one hidden layer, continuous activations of at most linear growth, and all its input weights in the span of $W$. The coefficients in that basis and output weights may also be optimized over any fixed compact set, as in \citet[Remark~1]{mze}. Joint continuity and the same envelope suffice in the proof. When the predicted overlap is unique for fixed $h$, or the fresh score is constant on the maximizing set, the theorem also gives a single test value. With auxiliary parameters optimized too, constancy must hold on the joint maximizing set of overlaps and parameters. This statement about global fits gives no efficient algorithm to find one.

\textit{Proof.}
Remove the teacher columns to leave a standard Gaussian matrix $X'$ in dimension $d-k$, independent of the marks $(g_i,y_i)$. Every frame with overlap $R$ has scores
\[
                  R^\top g_i+T_R Q^\top x'_i,\qquad Q\in\st(d-k,r).
\]
For a singular $T_R$, extend the isometry in the polar decomposition arbitrarily. The same sample of residual rows serves every $R$.

Apply Theorem~\ref{th:bothtests} to the residual matrix with marks $(G,Y)$, since $(d-k)/n\to u^2$. The maximum tests force the correct mark marginal and give a weakly compact set with bounded second moments.

To obtain quadratic transport we give some detail since $\phi$ need not be continuous. Fix $\xi\in\mathcal H$. First work with independent samples across sizes, so that conditioning on all the marks leaves the residual Gaussian arrays unchanged. Condition on a triangular array of typical marks for which the empirical mark measures converge in $W_2$ and conditional weak approachability of $\xi$ holds with probability tending to one. Such arrays have full probability by conditioning the almost sure assertion. Indeed convergence of the empirical mark measures holds almost surely for iid rows with a finite fourth moment by complete convergence for the second moment. For clarity, for a nonnegative random variable $V$ with $\E V^2<\infty$, truncating $n$ copies at $n$ costs a summable $n\PP(V>n)$. The fourth-moment bound for the truncated centered average is $O(n^{-2}+n^{-3}\E[V^4\1_{V\le n}])$, also summable by interchanging expectation and sum. For repeated sample sizes, use $ad\le n(d)\le bd$ with fixed positive $a,b$ for all large $d$, bounding the tail at $ad$ and truncating the fourth moment at $bd$ in the two series. Apply this to $V=\|G\|^2+|Y|^2$.
By Lemma~\ref{lem:trimprojection} the minimum quadratic transport error vanishes almost surely, conditionally and then unconditionally. Independence across sizes and the second Borel--Cantelli lemma imply summability of the failure probabilities at each fixed tolerance. Hence the almost sure distance conclusion transfers to every coupling across sizes. A countable $W_2$-dense subset of $\mathcal H$ suffices for simultaneous approachability. This proof gives convergence in probability with only $\E |Y|^2<\infty$, by coupling the rows of marks across sizes as prefixes of a single iid sequence and using their strong law.

Now take any sequence $R_n\to R$. Along a weakly convergent subsequence of the residual empirical triples the transformed laws tend weakly to $\xi_R$ for some $\xi\in\mathcal H$. Conversely any fixed residual fit approaching $\xi$ in $W_2$ also gives convergence of the transformed laws in that metric. To attain a prescribed law of label and fitted score without overlap constraints, minimize its empirical $W_2$ error over all frames to within $1/n$, using a countable dense set and the first sufficiently accurate frame. The criterion is observable. Conversely a deterministic weak limit in probability of any sequence of such fits is an almost sure limit along a subsequence, hence belongs to the displayed union. No access to the teacher is needed in the unrestricted problem.

For the upper bound in~\eqref{eq:overlapsup} use upper semicontinuity of the bounded-above integral on weak limits. For the lower bound approximate a maximizing $\xi$ by the preceding quadratic-transport fits. Its existence follows by compactness and upper semicontinuity. The same two arguments on $\mathcal H$, now using the fixed maximizing law for the lower bound, give continuity in $R$ and any auxiliary compact parameters. The subsequence criterion on $\mathcal R$ proves uniformity. The fresh score assertion follows by Gaussian rotation and dominated convergence.\fin

\lead{A nonconvex set of feasible laws.}
Take $k=r=1$, $Y=G$ and $u^2<2-4/\pi$. The laws of $(G,G)$ and $(G,-G)$ occur, yet their equal mixture does not. Neither endpoint overlap gives this mixture. At overlap $|\rho|<1$, write $t=\sqrt{1-\rho^2}$. The required residual would have $Z=(S-\rho)G/t$ with $S$ a fair sign given $G$. The Gaussian $B_1$ in the constant price test is independent of $G$, so $\E[Z B_1]\le \E|G B_1|/t=2/(\pi t)$ and
\[
             \E(Z-B_1)^2\ge 2/t^2-4/(\pi t)\ge 2-4/\pi .
\]
This exceeds the budget. Thus the set contains information that even all optimal training scores together would miss.

\subsection{The variational value in the multi-index conjecture}

For bounded continuous $h$ we spell out the relation to \citet[Conjecture~2.1]{mze}. Put $\alpha=1/u^2$. Choose a positive semidefinite matrix function $M$ on $[0,1]$ of integral $I-R^\top R$, a nonnegative nondecreasing function $\lambda$, and $C\succ0$. Start with step functions $M,\lambda$. Let $f_y(0,x)$ be the following backward calculation. Start with the terminal function
\[
       f_y(1,x)=\sup_z\{h(y,x+z)-z^\top C^{-1}z/2\}.
\]
Work backwards over consecutive constant intervals $[a,b]$ by the Gaussian log moment at mass $\lambda$ with covariance $(b-a)M$. Equivalently use the drift control in Section~\ref{sec:coolframe}. Then
\begin{equation}\label{eq:mzevalue}
 v_h(R)=\inf_{M,\lambda,C}
 \left\{\E f_Y(0,R^\top G)+
  \frac1{2\alpha}\int_0^1\tr\left[
       M(t)\left(C+\int_t^1\lambda(s)M(s)\,\dd s\right)^{-1}\right]\dd t\right\}.
\end{equation}
These conventions use the Gaussian semigroup solution on constant intervals, allowing degenerate diffusions. In particular we do not require a classical solution for continuous terminal data. Positive semidefinite terminal $C$ can be included by decreasing regularization $C+\epsilon I$ after the coefficient truncations below. The two terms are separately monotone in $\epsilon$ and the reward stays bounded, so this cannot lower the infimum. The feasible-law dual of \citet{mze} is therefore $V_{r,\alpha,\phi}(h)=\max_{R\in\mathcal R}v_h(R)$.

\textit{Proof.}
First take bounded Lipschitz $h$ and $T_R$ invertible. Apply~\eqref{eq:matrixzerotemp} with the initial mark $(G,Y)$ and payoff $h(Y,R^\top G+T_R x)$. Change covariance increments to $M(t)\dd t=T_R\,\dd S_t\,T_R$, terminal covariance to $T_R C' T_R$ and initial point to $R^\top G$. This gives~\eqref{eq:mzevalue}, since the initial conditional value averages over the marks and the trace pairing is invariant under the two congruences.

For singular $T_R$, write $T_R=H A H^\top$ on its range, with $H$ an orthonormal basis matrix and $A$ positive definite. The residual frame has only $\rank T_R$ relevant columns and the preceding calculation applies in that dimension to $h(Y,R^\top G+H A x)$. In the full formula $M=H M' H^\top$ almost everywhere. Restrict terminal shifts to the range of $H$, with covariance parameter $C'=(H^\top C^{-1}H)^{-1}$. This lowers the reward and leaves the trace term unchanged, since for any $D\succeq0$
\[
      H^\top(C+H D H^\top)^{-1}H=(C'+D)^{-1}
\]
by the Schur complement. Conversely take $C=H C'H^\top+\epsilon(I-HH^\top)$. The extra shift improves the value by at most $\epsilon\operatorname{Lip}(h)^2/2$. For rank zero the same argument leaves just the initial score.

For bounded continuous $h$ take a bounded sequence of Lipschitz majorants decreasing pointwise to $h$, using suprema against increasing multiples of distance. The maxima over $\mathcal H$ decrease to $v_h(R)$ by compactness. On the right every fixed step calculation decreases to the corresponding one for $h$, by bounded convergence and compactness of the effective terminal shifts for fixed $C$. Exchange the two infima. This proves the formula.
Finally allow integrable $M$ and nonnegative nondecreasing integrable $\lambda$ on $[0,1)$. At finite $\int\lambda\tr M$ let $D=M^{1/2}$, $A=(\lambda M)^{1/2}$. On a common standard Brownian motion $B$ use the control value
\[
     \sup_v\E\left[f_y\left(1,x+\int D\,\dd B+\int Av\,\dd t\right)
                           -\tfrac12\int\|v\|^2\,\dd t\right].
\]
The supremum runs over progressive square-integrable controls. On steps this is the same calculation by completing the square as in Section~\ref{sec:coolframe}. The feedback uses $v=A\nabla f$ for smooth terminal data and extra Brownian components in null directions can only randomize. For $H_0=\|h\|_\infty$ the terminal envelope is uniformly $L_C=2\sqrt{H_0}\|C^{-1/2}\|_{\op}$-Lipschitz. Indeed cap the quadratic penalty at $2H_0$ without changing the supremum and use the shifted point as variable. Near-optimal controls have expected energy at most $4H_0+o(1)$. Thus by comparing identical controls, It\^o isometry and Cauchy--Schwarz, the value changes by at most
\[
              L_C(\|D-\widetilde D\|_{L^2}
                       +2\sqrt{H_0}\|A-\widetilde A\|_{L^2})
\]
with Frobenius norms under the integrals. Truncate $\lambda$ and approximate the truncation uniformly by monotone steps. Average $M$ on refining intervals respecting these steps. Both $M$ and $\lambda M$ are approximated in $L^1$, so their square roots converge in $L^2$ by uniform integrability. The trace term converges by $C\succ0$. For $\int\lambda\tr M=\infty$, define the expression by the limit with $\lambda\wedge l$ as $l\uparrow\infty$. The reward increases by monotonicity of the log moments and stays bounded, and the trace term decreases and stays nonnegative. This convention is needed since the matrix integral in the conjecture can be infinite. These extensions leave the infimum unchanged.\fin

\subsection{Bounded scores without label moment assumptions}\label{sec:free-label}

For bounded continuous scores the result extends beyond the sub-Gaussian
labels of \citet[Assumption~1.1]{mze} to arbitrary almost surely finite
real labels. We use the conventions of~\eqref{eq:mzevalue} for the
functional in their Conjecture~2.1.

\begin{corollary}\label{cor:unbounded-labels}
Let $Y=\phi(G,\epsilon)$ be any almost surely finite real label in the
model of Theorem~\ref{th:multierm}. The weak-limit characterization still
holds, with the mark $Y$ represented in the tests by $\arctan Y$ and
transformed back in the output law. For each bounded continuous $h$,
the uniform convergence over overlaps in~\eqref{eq:overlapsup} holds
almost surely, and the limit is given by~\eqref{eq:mzevalue} with the
original label. The fresh score conclusion continues to hold.
\end{corollary}

\noindent\textbf{Proof.}
Use the bounded label $Y'=\arctan Y$. Its position in the initial information
is unchanged, since the inverse is measurable. Almost surely the empirical
label marginals converge weakly to their common law. This follows, even for
a triangular array, by bounded concentration at a countable set of continuity
points. All limit laws of label and fitted score for the transformed problem
therefore assign zero mass to $Y'=\pm\pi/2$. The inverse map, defined
arbitrarily outside the open interval, is continuous almost everywhere for
each such law. By the mapping theorem, attaining an encoded law implies
weak attainment of the decoded law along the same sequence. The reverse
implication follows from continuity of the encoding. The statement applies
unchanged with prescribed overlaps. For a prescribed observable law without an overlap constraint,
minimize bounded-Lipschitz distance to it over a countable dense sequence
of frames. Select the first frame within $1/n$ of this infimum. The
empirical law is continuous in the frame, and this selection is measurable
in the data and uses no teacher coordinates. No assertion of quadratic transport
for the original labels is needed.

For an integer $K\ge1$, define the bounded continuous score $h_K(y',z)$ by
clipping $y'$ to $[-\arctan K,\arctan K]$, taking its tangent and evaluating
$h$ at that label and $z$. The change in the empirical optimum at any
overlap is bounded by
\[
  2\|h\|_\infty\,n^{-1}\sum_{i=1}^n\mathbf 1_{\{|y_i|>K\}}.
\]
Almost surely for every integer $K$ this bound converges to
$2\|h\|_\infty\Pr(|Y|>K)$, again by bounded concentration. The same latter
bound applies to every feasible limiting law and to the fresh expected score.
For fixed variational parameters, the backward calculation has the same
terminal reward if $|Y|\le K$, and its value always lies between
$-\|h\|_\infty$ and $\|h\|_\infty$. The trace cost is unchanged.
Consequently the same bound holds after averaging, taking infima and
regularizing, uniformly in the overlap. Apply the bounded-label theorem
for each $K$ and let $K$ tend to infinity. Uniform convergence also preserves
continuity of the limiting value on the overlap set.\fin

\section{Scope of the verification}
The \href{https://github.com/joshnunley/gaussian-projection-pursuit/tree/v2.1.0}{companion} contains complete Lean~4 proofs of Theorems~\ref{th:matrixpressure}, \ref{th:bothtests} and~\ref{th:multierm}, the variational formula~\eqref{eq:mzevalue} and Corollary~\ref{cor:unbounded-labels}. No result of another paper is assumed, and Lean reports only its three standard axioms. The companion also proves Lemma~\ref{lem:trimprojection}, the lower semicontinuity in~\eqref{eq:matrixlost}, the tests~\eqref{eq:singlelaw}, the limit~\eqref{eq:matrixzerotemp} of the largest average, the form~\eqref{eq:coolcost} of the cost, and the example of a nonconvex set of laws in Section~\ref{sec:multierm}.

In Theorem~\ref{th:matrixpressure} the convergence in mean is proved in $L^1$, for any numbers of rows with $M/N\to\alpha$, and the bound $\alpha rL^2/(2J)$ holds for every $J\ge1$. In Theorem~\ref{th:bothtests} the marks take values in a Euclidean space, and no moment of the marks is needed. The formal schedules run through each linear piece in unit time, which changes neither the costs nor the values $V(S,K)$. In Theorem~\ref{th:multierm} the labels take values in a Euclidean space, and the dimensions satisfy $d\ge k+r$. Formula~\eqref{eq:mzevalue} is proved for step functions $M$ and $\lambda$ and $C\succ0$, at every $R\in\mathcal R$.

The formal proof follows Sections~\ref{sec:spinsupport} to~\ref{sec:multierm} with these differences. Lemma~\ref{lem:treeframes} uses products of the kernels in place of powers of their convex combinations. In the lower bound the number of rows is interpolated linearly between integers, and the trees stay fixed while the dimension grows. For steps of equal length, raising each jump time to the next grid point leaves the increments unchanged. It lowers the cost, since $\{\log\det(R+sA)-\log\det R\}/s$ decreases in $R$ and in $s$, and the recursion can then be compared one step at a time. This replaces the duality in Lemma~\ref{lem:matrices}. For singular $T_R$ formula~\eqref{eq:mzevalue} is proved without restricting to the range of $T_R$. One inequality uses the terminal matrix $T_RCT_R+\epsilon I$, and the other the limit $\epsilon\downarrow0$ of $(T_RC^{-1}T_R+\epsilon I)^{-1}$. In Corollary~\ref{cor:unbounded-labels} the bounds on the best scores pass to the original label directly by weak convergence, and the labels are clipped only for~\eqref{eq:mzevalue}.

Some secondary statements have only the written proofs given here. They are the duality in Lemma~\ref{lem:matrices}, the bound~\eqref{eq:presscompact} for grid minimizers, the extension of~\eqref{eq:mzevalue} to integrable $M$ and $\lambda$ and to singular $C$, and the remarks on auxiliary parameters and on labels with two moments in Section~\ref{sec:multierm}. No numerical optimization or external computational certificate enters the proofs.

Joshua Nunley directed the research. OpenAI Codex contributed to the
mathematical arguments, proofs, writing and technical reviews.
Claude (Anthropic) formalized Theorems~\ref{th:matrixpressure}, \ref{th:bothtests} and~\ref{th:multierm}, formula~\eqref{eq:mzevalue} and Corollary~\ref{cor:unbounded-labels} in Lean (244 of the 448 modules), working from the written proofs by OpenAI Codex (GPT-6), which also wrote the remaining modules.
These automated reviews do not constitute human verification.

\end{document}